\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bit Oblivious Transfer Lower Bounds for Explicit and Random Functions},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}

\title{\bfseries\fontsize{17}{20}\selectfont Bit Oblivious Transfer Lower Bounds\\[2pt] for Explicit and Random Functions}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How many ideal bit oblivious transfers are necessary to compute
a Boolean function on two $m$-bit inputs with perfect privacy?
We give a deterministic polynomial-time family requiring
$2m-O(\sqrt{m\log m})$ calls. A uniformly random truth table
requires at least $3.006085032014m-O(\log m)$ calls with probability
tending to one. Aggarwal, Gupta, Mukherjee, Nguyen and Obremski
proved a lower bound of about $1.262m$ for almost all functions.

We charge worst-case calls in either direction, allow unrestricted
public interaction and require perfect passive security with one
output recipient. For the explicit family we split the local
records of the transfers between the two parties and recombine
executions to obtain monochromatic rectangles. For random tables
we bound the number of input pairs prescribed by two lists of
local records. An auxiliary noisy observation of the transfer
correlations turns that counting bound into an information
inequality.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed an investigation with OpenAI's Codex of open
problems in secure computation. He asked for a further search for
substantial results missed in earlier manuscripts and selected
the bounds for explicit functions and random functions for a
joint treatment. He requested verification and comparison with
prior work before publication.

OpenAI's GPT-6.3 Astra developed the rectangle argument, the
polynomial evaluation construction and the conditional counting
method. Separate model runs reconstructed the proofs and examined
the effect of conditioning on public transcripts. Codex wrote
the manuscript, checked the information constants by rational
arithmetic and formalized the finite explicit bound and the
random-table theorem for adaptive protocols in Lean. It uses second
moments and permutations of the transfer edges.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
A bit oblivious transfer lets a receiver choose one of two bits
without revealing the choice to the sender or learning the other
bit. How many such calls must two parties make to compute one
Boolean answer if ordinary communication is free?

Let $q(F)$ denote the minimum worst-case number of calls with
perfect correctness and perfect passive privacy, where only Bob
gets the answer. Both parties have $m$-bit inputs. Calls can go in
either direction, adaptively. The precise model is in
Section~\ref{sec:model}. Aggarwal, Gupta, Mukherjee, Nguyen and
Obremski~\cite[Theorem D.25]{AGMNO} proved a lower bound of
$(2/\log_2 3)m-O(\log m)$ for almost all tables. Their explicit
bounds for inner product and other functions charge one-sided AND.
An OT can implement such an AND, so a lower bound for AND alone
does not give the same lower bound for OT.

\begin{theorem}\label{thm:explicit}
There is a deterministic polynomial-time computable family $F_m$
with $q(F_m)\ge 2m-O(\sqrt{m\log m})$.
\end{theorem}

\begin{theorem}\label{thm:random}
For a uniformly random Boolean function $F$ on two $m$-bit inputs,
with probability tending to one,
\[
 q(F)\ \ge\ (2m-16\log_2 m-O(1))/\kappa,\qquad
 3.006085032014 < 2/\kappa < 3.006085032015.
\]
The constant $\kappa$ is specified in \eqref{eq:constant}.
\end{theorem}

\pa{Proof ideas}
First fix the public transcript and half of the local transfer
records on each side, choosing opposite halves. One record per
call suffices to recombine compatible local histories. Each
resulting rectangle of ones must have a small side for the
function we construct. The other party's full view leaves at
most two possibilities per missing record. Privacy translates
these two facts into a lower bound on calls.

For a random table, lists of records can specify very few cells
relative to their description length. We turn this into a bound
on the input entropy left after conditioning, in terms of the
mutual information of the two records. As an analytical device
we reveal a noisy observation of each transfer. It reduces the
remaining correlation while keeping both input posteriors
diffuse. The critical estimate controls the realized posterior
after conditioning on the entire interactive transcript.

\pa{Related work}
Random OT conversion and reversal go back to Wolf and
Wullschleger~\cite{WW}. Winkler and Wullschleger~\cite{WiW}
give information bounds for secure function evaluation.
Goyal, Narayanan and Prabhakaran~\cite{GNP} relate OT to balanced
embeddings. The replay argument in \cite[Lemma D.6]{AGMNO} is
particularly close to the one we use. Our explicit family uses
the folded Wronskian method of Guruswami and Kopparty~\cite{GK}.
Counting arguments for private simultaneous messages appear in
Applebaum et al.~\cite{AHMS}. Ball~\cite{Ball} samples two lists
and uses a second moment to compress a random table for conditional
disclosure of secrets. Here compatibility of transfer records
prescribes cells. We weight the sampled pairs by a conditional
density ratio and bound the shared-index terms using privacy.

The bounds leave a large gap. For example, the one-bit-per-player
private simultaneous messages construction of Ball, Podolskii and
Prior~\cite{BPP} gives an upper bound of $m^{O(\log m)}$ on
$q(F)$ for all $F$. Alice samples the shared randomness of the
$2m$ encoders and sends the blocks for her bits. She offers the
two possible values of each position in each of Bob's blocks
through bit OT, with the corresponding input bit as his choice.
Bob gets exactly the encoded transcript together with his own
choices. Its privacy follows from that of the simultaneous
messages, and Alice learns no choices.

\section{The model}\label{sec:model}
Write $N=2^m$ and identify inputs with $[N]$. All logarithms
are to base two unless indicated. A protocol has independent,
finitely supported private tapes and no shared setup. It permits
arbitrary public messages and public call events, including their
directions, in the usual protocol tree. In a call the sender
supplies $(u_0,u_1)$ and the receiver supplies $c$ and obtains
$u_c$. There is no other output of the call. The cost $q$ is the
maximum number of calls over all inputs and tapes in the support.
Every execution terminates. Pad shorter executions with fixed
dummy transfers. There is no bound on ordinary communication as
a function of $q$.

Alice's full view law depends only on $x$. Bob's depends only on
$(y,F(x,y))$. The views include inputs, tapes, the public transcript,
local transfer records and any output. Bob must output $F(x,y)$
exactly. This is the model of \cite[Definition D.1]{AGMNO} after
transposing the output convention and the table. We use independent
uniform inputs $X,Y$ for the analysis.

\section{A rectangle bound}
Each call has two local records, a sender pair and a receiver
choice with its received bit. Each record has exactly two compatible
opposite records. This includes the case of equal sender bits,
since the receiver's choice belongs to its record.

\begin{lemma}\label{lem:rectangle}
Suppose the density of ones in $F$ is $\rho>0$ and there is no
all-one $D$ by $D$ rectangle. Every protocol satisfies
\[
 \rho\le \frac{D}{N}\left(2^{\floor{q/2}}+2^{\ceil{q/2}}\right),
 \qquad q\ge 2m-2\log D+2\log\rho-3.
\]
\end{lemma}
\begin{proof}
Fix a partition of the call positions into sets $I,J$ of sizes
$\floor{q/2},\ceil{q/2}$. Write $Z$ for the public transcript
together with Alice's records in $I$ and Bob's in $J$.
Let $U_z$ be the Alice inputs admitting any execution at $z$,
and $V_z$ the Bob inputs admitting one at $z$ with output one.

Then $U_z\times V_z$ is all ones. Combine an Alice witness for
one input with a Bob witness for the other. Each prescribed public
message is consistent with both histories. In a call in $I$ the
Alice record agrees between the two witnesses, so it is compatible
with Bob's selected record. In $J$ use Bob's record instead.
Induction preserves both histories through termination, including
all adaptive choices. The two selected tapes have positive joint
probability by independence. Correctness gives the assertion.

Conditional on any complete Alice view, $Y$ is uniform and there
are at most $2^{|J|}$ possible values of $Z$. The event of output
one and $|V_Z|<D$ therefore has probability at most $2^{|J|}D/N$.
For Bob fix $Y=y$ and put $C_y=\{x:F(x,y)=1\}$. Given his view
with output one, $X$ is uniform on $C_y$ by correctness and
privacy. The chance that $|U_Z|<D$ is at most $2^{|I|}D/|C_y|$.
Multiply by $|C_y|/N$ to include the output event. Empty fibers
contribute zero. Every execution with output one falls into at
least one of the two events. Adding their bounds proves the first
inequality. The sum of powers is at most $2^{q/2+3/2}$.
\end{proof}

\subsection{An explicit family}
Let $k=\ceil{\log(32m+1)}$, $n=\floor{m/k}$,
$h=\ceil{\sqrt n}$ and $M=\ceil{4n/h}$. We may assume $n\ge64$,
using a constant function at smaller lengths. Take
$K=\mathbb F_{2^k}$ and a multiplicative generator $g$.
Interpret the first $kn$ bits of each input as the coefficients
of a polynomial of degree less than $n$ over $K$. Define
\[
 E_s(P)=\big(P(g^{6hs+j})\big)_{0\le j<6h},
       \qquad 0\le s<M .
\]
Output one exactly when $E_s(P)$ and $E_s(Q)$ are orthogonal
under the ordinary $K$-valued dot product for every $s$.
The field size is $O(m)$. Enumeration of monic candidates and
trial division, followed by enumeration of generators and their
powers, gives deterministic polynomial time with fixed tie
breaking. At fixed $P$ these are at most $M$ homogeneous linear
conditions on $Q$, hence $\rho\ge 2^{-kM}$.

\begin{lemma}
If a polynomial subspace $W$ has dimension at least $4h$, then
$\dim E_s(W)>3h$ for all but strictly fewer than $2n/h$ indices.
\end{lemma}
\begin{proof}
Choose $4h$ polynomials $P_i$ in $W$ with distinct degrees $d_i$
by elimination. In the determinant
\[
 \Delta(X)=\det\big(P_i(g^j X)\big)_{1\le i\le4h,\ 0\le j<4h}
\]
the coefficient of degree $\sum_i d_i$ is the product of leading
coefficients times the Vandermonde determinant on $g^{d_i}$.
It is nonzero since $g$ has order greater than $n$.
The degree is at most $4h(n-1)$.

For a deficient block every window of $4h$ consecutive columns
has rank at most $3h$. At each of the $2h+1$ corresponding
points $g^{6hs+t}$, $0\le t\le2h$, a constant invertible row
operation makes at least $h$ rows vanish upon evaluation. Each
entry in these rows has the corresponding linear factor. Thus
the determinant has multiplicity at least $h$ there, in any
characteristic. All counted points are distinct since
$6hM\le24n+6h\le30n<2^k-1$. The number of deficient blocks is
at most $4h(n-1)/(h(2h+1))<2n/h$.
\end{proof}

Take $D=2^{4kh}$. Since each polynomial has $2^{m-kn}<2^k$
preimages, $D$ inputs span a polynomial space of dimension at
least $4h$. In an all-one rectangle the two spans have orthogonal
images at every block, by bilinearity. If both sides have size
at least $D$, some block has both image dimensions greater
than $3h$, as the union of the two exceptional sets has size
less than $4n/h\le M$. This contradicts nondegeneracy of the
dot product in dimension $6h$. Lemma~\ref{lem:rectangle} yields
$q\ge2m-8kh-2kM-3$, proving Theorem~\ref{thm:explicit}.

\section{Random tables and compatible records}\label{sec:replay}
We may assume $q\le4m$ for Theorem~\ref{thm:random}.
We use two properties which hold for a uniformly random table
with probability tending to one. First, every column contains at
least $N/3$ entries of each bit and every pair of rows agrees
somewhere. The failure probability is at most
$2N\exp(-N/18)+\binom N2 2^{-N}$ by Hoeffding and a union bound.
The second property concerns lists and will be given below.

\pa{Random transfers}
For analysis replace the calls by $q$ independent random transfers,
each an edge between $A=(a_0,a_1)$ and $B=(c,a_c)$ given by
three independent uniform bits. For Alice sending $(h_0,h_1)$
and Bob choosing $b$, Bob sends $d=b\oplus c$ and Alice sends
$t_j=h_j\oplus a_{j\oplus d}$ for $j=0,1$. Bob gets $h_b$.
For the reverse direction Bob uses sender pair
$(a_c,a_c\oplus c)$ and Alice uses receiver record
$(a_0\oplus a_1,a_0)$. These are local bijections carrying
the edge law to the reversed edge law, since
$a_c\oplus c(a_0\oplus a_1)=a_0$.

The original protocol resumes using only its original logical
state. Conditional on the original execution, a sender sees a
fresh fair mask pair and independent fair $d$ with the ciphertexts
determined locally. A receiver sees a fresh fair pair $(c,a_c)$,
the corresponding $d$, the determined selected ciphertext and
an independent fair unselected ciphertext. The bijections undo
the reversal for each local view. Since original choices are
independent of the extra coins, these simulations concatenate,
so the expanded views still satisfy privacy.

Let $U=A^q,V=B^q$ be the two sequences, $T$ the expanded
public transcript, $Z=F(X,Y)$ and $D=(X,U), E=(Y,V,Z)$.
Write $L,R$ for the inputs, private tapes and random transfer
records on the two sides, before any messages. Alice's privacy
makes the law of $T$ constant along a row. Bob's equates it
between any two rows agreeing somewhere. Thus $T$ is independent
of $(X,Y)$. Also, given $(E,T)$, $X$ is uniform on the output
fiber. Given $(D,T)$, $Y$ is uniform. Their realized posterior
probabilities are at most $3/N$ and $1/N$, respectively.

\pa{Replay}
Let $G_{uv}$ indicate compatibility in all $q$ positions. For
fixed $t$ let $\alpha_{xu}$ and $\beta_{yvz}$ be the probabilities
on independent tapes of consistency with the prescribed local
actions, requiring output $z$ on Bob's side. Then
\[
 \Pr[U=u,V=v,T=t,Z=z\mid x,y]
 =2^{-3q}G_{uv}\alpha_{xu}\beta_{yvz}.
\]
Indeed, with the masks fixed the expanded protocol consists
only of public actions, each tested on one local tape. Every
compatible pair from the two marginal supports at $t$ therefore
prescribes the correct cell $F(x,y)=z$. This remains true for
marginal records retained by further conditioning, since the
pair can be replayed at $t$ \emph{before} that conditioning.

\pa{The list property}
For any $q\le4m$ and integer $n\ge1$, take two ordered lists
of $n$ records each of types $D,E$. Every compatible cross-pair
prescribes a cell and its bit. If all prescriptions are correct,
then with high probability over the table, simultaneously
for all such lists,
\begin{equation}\label{eq:lists}
       \#\{\text{distinct prescribed cells}\}\le24mn .
\end{equation}
Indeed the lists require $(4q+2m+1)n$ bits. If they prescribe
$k$ cells, their probability of correctness is at most $2^{-k}$,
including zero for conflicting prescriptions. The failure
probability is at most $(4m+1)\sum_{n\ge1}2^{(1-6m)n}=o(1)$.
No transcript or protocol needs to be described.

\section{A conditional counting lemma}
Fix a table with both properties of Section~\ref{sec:replay}.
All random variables below are finite. Write $H$ for entropy
and $I$ for mutual information in bits.

\begin{lemma}\label{lem:count}
Let $S$ determine $T$. Suppose the event that either realized
posterior $\Pr[X\mid E,S]$ or $\Pr[Y\mid D,S]$ exceeds
$\epsilon=m^{-16}$ has probability at most $m^{-4}$. Then
\[
 H(X,Y\mid S)-I(D;E\mid S)\le16\log m+O(1).
\]
\end{lemma}
\begin{proof}
Fix $S=s$ of positive probability and use conditional laws
throughout the next three paragraphs. Denote a cell by $a=(x,y)$,
its probability by $b_a$, and the ratio $p(d,e)/(p(d)p(e))$
by $r(d,e)$, zero off joint support. Call a pair good when both
posterior bounds hold. For a dyadic bin $\lambda\le b_a<2\lambda$
let $J$ consist of good pairs in this bin with $r\le\tau/\lambda$,
where $\tau=m^{-16}$. Put $p_J=p(J)$.

Draw two independent lists, each of $n$ independent samples from
the corresponding marginal. For each $a$ let $M_a$ be the average
over their $n^2$ cross-pairs of $r\one_{J,a}$, where the indicator
also requires the specified cell. Then $\E M_a=p(J,a)$ and
\begin{equation}\label{eq:second}
 \sum_a\E M_a^2\le p_J
 \left(2\lambda+\frac{2\epsilon}{n}+\frac{\tau}{\lambda n^2}\right).
\end{equation}
For disjoint sample indices sum $p(J,a)^2\le 2\lambda p(J,a)$.
A shared first index gives $\E[p(J,a\mid D)^2]$. Whenever this
conditional probability is positive it is at most $\epsilon$,
since the cell fixes $Y$ and the cutoff on $p(Y\mid D,s)$
then holds. The shared second index is symmetric. Each such
class has fraction at most $1/n$. For both indices shared the
squared weight is at most $\tau/\lambda$ times the weight.

Every positive $M_a$ comes from a compatible pair. Replay and
\eqref{eq:lists} bound the number of positive $M_a$ by $24mn$.
Cauchy--Schwarz gives
$p_J^2\le\E(\sum_a M_a)^2\le24mn\sum_a\E M_a^2$.
When $\lambda\le m^{-8}$ take $n=\ceil{m^{-8}/\lambda}$.
The parenthesis in \eqref{eq:second} is at most $5\lambda$
and $n\lambda\le2m^{-8}$. Thus $p_J\le240m^{-7}$, also
when $p_J=0$. When $\lambda>m^{-8}$, conditioning on $D$
gives $p(J,a)\le\epsilon$ for each cell. At most $1/\lambda$
cells occur, so $p_J\le m^{-8}$.

Return to the random $S$. Put $Q=-\log b_{(X,Y)}-\log r(D,E)$,
using the respective conditional laws given $S$. Cells of mass
below $2^{-3m}$ have total mass at most $2^{-m}$. The others
occupy at most $3m+1$ dyadic bins. If $Q>16\log m$ on a good
pair in a retained bin, then $r<\tau/b_a\le\tau/\lambda$.
Adding the bad probability gives $\Pr[Q>16\log m]=O(m^{-4})$.
For $u\ge0$ the probability that $-\log b_{(X,Y)}>3m+u$ is at
most $2^{-m-u}$ by counting. Also $\E[1/r]\le1$ on joint samples,
so $\Pr[-\log r>u]\le2^{-u}$. Integrating the two tails gives
$\E[(Q-3m)_+]\le(1+2^{-m})/\ln 2$. Hence
$\E Q\le16\log m+O(1)$. The left side in the lemma is exactly
$\E Q$.
\end{proof}
\section{A noisy observation of the transfer graph}
The eight compatible edges of a random transfer form a cycle.
Index them consecutively modulo eight. For each independent
transfer add noise to its edge index modulo eight, independently
of everything else. Let $W$ be the resulting sequence. This
variable is used only in the analysis. Take the noise law
and the average of two consecutive translates to be
\[
 \pi=(1,22,80,80,22,1,0,0)/206,\qquad
 \pi_+=(1,23,102,160,102,23,1,0)/412.
\]
Each $W_i$ is uniform. Conditional on either endpoint the law
is a translate of $\pi_+$, since each endpoint is incident to
two consecutive edges. Put
\begin{equation}\label{eq:constant}
 h=H(\pi),\qquad g=H(\pi_+),\qquad s=g-h,\qquad
 \kappa=4g-3h-2.
\end{equation}
Since $H(A)=H(B)=2$ and $H(A,B)=3$, the chain rule gives
\[
 I(A;B\mid W_i)=2g-h-2,\qquad
 I(W_i;A\mid B)=I(W_i;B\mid A)=s.
\]

\begin{lemma}\label{lem:diffuse}
For all sufficiently large $m$, $S=(T,W)$ satisfies the hypothesis
of Lemma~\ref{lem:count}.
\end{lemma}
\begin{proof}
The transcript may correlate the transfer records. We apply
concentration only to a sum defined before conditioning on $T$.
On realized variables factor the posterior ratio as
\[
\frac{p(X\mid E,T,W)}{p(X\mid E,T)}
=\frac{p(W\mid X,E,T)}{p(W\mid U,V)}
 \frac{p(W\mid U,V)}{p(W\mid V)}
 \frac{p(W\mid V)}{p(W\mid E,T)} .
\]
All denominators are positive almost surely. Conditional on
$(X,E,T,U,V)$ the distribution of $W$ is the first denominator,
so the first ratio has conditional expectation at most one.
Indeed its expectation sums the numerator over the support of
the denominator. Conditioning on $(E,T)$, which determines $V$,
does the same for the last ratio. Each exceeds $2^{0.03m}$
with probability at most $2^{-0.03m}$.

The logarithm of the middle ratio is an unconditional sum of
$q$ independent variables with mean $s$ per term. Each likelihood
ratio on the support is between $1/206$ and $2$, by the two
noise laws. The log range has length at most nine. If $q>0$,
Hoeffding's inequality bounds the chance of exceeding
$qs+0.03m$ by $\exp(-2(0.03m)^2/(81q))$.
If $q=0$ the sum is zero. We have $s<0.22$, as checked below.
Since $q\le4m$, the original bound $3/N$ gives a posterior at
most $3\cdot 2^{-0.03m}$ outside exponentially rare exceptions.
For $Y$ given $(D,T,W)$ exchange $U,V$ in the argument and start
from $1/N$. A union bound proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:random}]
At a public prefix $C$, an Alice message $M$ is determined by
$(L,C)$. Conditional mutual information decreases by
$I(M;R\mid C,W)$ on revealing the message, by the chain rule.
Use the symmetric identity at Bob sends. The public schedule
and termination are part of the protocol, and we can pad to its
maximum public length since the inputs and tapes have finite
support. Bob's output is determined by $(R,T)$. Thus
\begin{equation}\label{eq:remaining}
 I(D;E\mid T,W)\le I(L;R\mid T,W)\le I(L;R\mid W)
                   =q(2g-h-2).
\end{equation}
For the other direction of the estimate we must bound the
information about the inputs disclosed by $W$ in the presence
of $T$. Privacy gives $I(X;R\mid T)\le I(X;R,T)\le I(X;Y,Z)\le1$
and $I(Y;L\mid X,T)=0$. Consequently
\begin{align*}
 I(X,Y;W\mid T)
 &\le I(X;R,W\mid T)+I(Y;L,W\mid X,T)\\
 &\le 1+I(W;L\mid R,T)+I(W;R\mid L,T)\\
 &\le 1+I(W;L\mid R)+I(W;R\mid L)=1+2qs.
\end{align*}
The second line uses $X$ in $L$ and $Y$ in $R$. For the third,
$T$ is determined by $(L,R)$, so conditioning additionally on $T$
reduces the first disclosure by $I(W;T\mid R)$ and analogously
for the other. Since $H(X,Y\mid T)=2m$, Lemmas~\ref{lem:count}
and \ref{lem:diffuse} together with \eqref{eq:remaining} now give
\[
  2m-1-16\log m-O(1)\le q(2s+2g-h-2)=q\kappa .
\]

For reproducibility, reduce logarithms by powers of two to
$1\le u\le2$ and put $t=(u-1)/(u+1)$. Sum
$2\sum_{j=0}^{15}t^{2j+1}/(2j+1)$ to approximate $\ln u$
from below. The geometric bound for the remaining terms is
$2t^{33}/(33(1-t^2))$. Using rational endpoints also for
$\ln 2$ gives
\[
 0.210388004566<s<0.210388004567,\qquad
 0.665317174564<\kappa<0.665317174565 .
\]
Applying the reciprocal to the unrounded rational bounds gives
$3.006085032014<2/\kappa<3.006085032015$. In particular the
case $q>4m$ already satisfies the conclusion.
\end{proof}

\section{Conclusion and Open Questions}
A split of the transfer records gives an explicit family with
cost close to twice the input length per party. For almost all
functions the conditional counting bound makes the leading
coefficient greater than three. Can one prove a superlinear
lower bound for a Boolean function in this model? Can an explicit
polynomial-time family attain the leading coefficient proved
here for random tables?

\appendix
\section{Formal verification}
The file \texttt{BitOT.lean} imports Mathlib. All names below
are relative to \texttt{BitOT}.

\pa{Explicit tables}
\texttt{reversal} and \texttt{transmission} give the local identities.
For a finite public transcript alphabet, \texttt{Local.prob}
is the product of two nonnegative local weights on compatible
records and zero elsewhere. Bob's weight includes his output.
The equations in \texttt{Local.Private} impose the correct output
law and equality of the two record marginals under the respective
privacy conditions. For Bob we need this equality only on ones.
\texttt{Local.views} derives the replay property and the two
marginal bounds. \texttt{Trace.cross} recombines records.
\texttt{Views.count} derives the two powers of two and applies
\texttt{rectangle\_mass}.

In \texttt{Fold}, \texttt{determinant} and \texttt{degree\_bound} treat nonzero
polynomials whose degree powers of $g$ are distinct.
\texttt{of\_rank} uses elimination over the field. \texttt{multiple}
and \texttt{window} prove divisibility at each deficient window.
\texttt{few} counts roots with multiplicity assuming distinct
evaluation points. \texttt{no\_orthogonal} rules out two such
families orthogonal at every block when $Mh\ge4n$.

\texttt{Fold.choose\_differences} uses the leading degrees of
pairwise differences in place of a basis. Restriction to those
coefficients distinguishes all distinct input polynomials.
\texttt{Fold.no\_rectangle} uses bilinearity on the differences.
\texttt{Fold.density} subtracts a representative of each measurement
fiber. With $kn\le m<k(n+1)$, $2^{m-kn}$ copies of each polynomial,
a field of size $2^k$, powers of $g$ distinct through exponent
$6hM-1$, $h,n>0$ and $Mh\ge4n$, \texttt{Local.explicit} gives
$q\ge2m-8kh-2kM-3$ under the local probability equations.

\pa{Random tables}
\texttt{list\_count} and \texttt{list\_fraction} count tables under
consistent prescriptions and the given description-length bound.
In \texttt{Sampling}, \texttt{independent} and \texttt{second} use finite
product laws. \texttt{mean\_lists} and \texttt{moment} derive the first
and second moment estimates for nonnegative cell weights from
their pointwise, marginal and mass bounds. \texttt{list\_cauchy}
and \texttt{bin\_bound} use the support-size bound on each pair of
lists. \texttt{likelihood} proves the likelihood-ratio tail estimate
and \texttt{posterior} combines the three logarithmic bounds.
\texttt{inverse\_mean}, \texttt{cell\_mean} and \texttt{information\_tail}
give an expectation bound from the exceptional probability and
the inverse moments. \texttt{Noise.constants} proves the three
decimal intervals using Mathlib's logarithm series with 22 terms.
\texttt{Sampling.call\_bound} converts the three information
inequalities to the stated numerical coefficient.

\pa{From records to the random-table bound}
\texttt{Random.typical} fixes the compatibility graphs before
choosing the table. For all sufficiently large $m$, the fraction
of tables excluded is at most $(4m+1)2^{-3m}$. For every other
table, every call count $q$ and every finite instance of
\texttt{Random.Records}, \texttt{Random.Records.calls} proves
\[
                  2m-16\log_2 m-C\le q\kappa
\]
with an absolute constant $C$. The exceptional set in
\texttt{Random.random\_tables} uses lists of length at most the
number of cells. Longer lists satisfy the claimed sparsity
automatically. \texttt{Random.sparse\_lists} passes from replay
at a common transcript to the list bound for conditioned samples.

\pa{Adaptive protocols}
\texttt{Random.OT.adaptive} proves the same bound directly for
the protocols of Section~\ref{sec:model}. In \texttt{Random.OT},
\texttt{Protocol} starts with independent finite local seeds
including the uniform inputs. The type \texttt{Runs} records
local histories as partitions. A public action refines the
transcript by a function of the speaker's history. An unused
call position takes a public direction and local arguments,
then adds the received bit to the receiver's history. We use
the padded form with $q$ calls and fixed public speaking slots,
allowing silence. Correctness requires Bob's history to determine
the entry. \texttt{Private} expresses passive privacy by tests
of the complete history on each allowed input and output fiber.

\texttt{correct} and \texttt{local\_wire} check recovery of the
logical record and locality of the mask messages. The reverse
orientation shifts the edge index by one. For fixed logical
arguments the public triple is a permutation of the eight edges
(\texttt{permutes}). Each endpoint can be recovered from its
own logical record and this triple (\texttt{recover}).
\texttt{expand}, \texttt{simulation} and \texttt{privacy} therefore
give an interactive transcript and both posterior identities.
\texttt{Protocol.replay} mixes compatible executions at a common
transcript. \texttt{ratio}, \texttt{uniform}, \texttt{tip\_law}
and \texttt{channel} derive the initial density ratio, the law
of $W$ and the conditional noise products from independent edges
and noise. \texttt{Protocol.records} assembles the instance of
\texttt{Random.Records}.

In \texttt{Sampling.Space}, \texttt{conditioning} uses a likelihood
ratio with expectation at most one. \texttt{transcript} and
\texttt{residual} bound the conditional information through the
public messages. \texttt{dyadic} derives the cell weights and both
marginal estimates and handles the two bin sizes. \texttt{count}
sums the bins and bounds the discarded tail.
\texttt{Channel.variance} and \texttt{diffuse} use second moments.
The formal proof needs only an $O(1/m)$ exceptional probability,
since the tail charge is linear in $m$. It takes posterior cutoff
$m^{-8}$ and uses the mean posterior before observing $W$.
For example, $\mathbb E[\Pr(X\mid Y,Z)]$ at the realized input is at most
$2/2^m$ by counting the output fibers for each $Y$.
Thus it needs no separate balance condition on the columns.
\texttt{Random.Records.leak} bounds disclosure to finish the argument.

For explicit tables the text also supplies the encoding of binary
inputs, the choices of field and parameters, and the running time.

\href{https://github.com/guyz/papers/tree/mpc-v4/2026/mpc/bit-ot}{Lean sources and verification guide}.

\end{document}